\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.01in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\diag}{diag}

\begin{document}
\title[Entropy curvature and relation degrees]{Entropy Curvature and the Degrees of Additive Relations}
\date{Preprint, December 2026}
\begin{abstract}
Condition on the sum of \(k\) independent samples from a law \(p\)
supported on \(m\) elements of an abelian group. Join letters that
can occur together at the given total. The conditional entropy
\(C_k\) of their common component is positive precisely in the
degrees of minimal homogeneous generators of the additive relation
ideal. A prefix-free family for each cut of the alphabet gives
\(\sum_{k\ge2}2^k C_k\le 2^m(1-\sum_x p(x)^2)\log 2\).
The base two is optimal even over the integers. For laws on three
distinct integers we determine the unique maximizer up to affine
equivalence and the first correction to the sharp asymptotic
constant. At length \(k\ge2\) the complexes of feasible
subsets have exactly the homotopy types of nonempty finite simplicial
complexes of dimension at most \(k-2\). Consequently torsion in
homological degree \(i\ge2\) first occurs at length \(i+2\), where
every finite abelian group is realizable. Compressed conditional
transitions recover the real Betti numbers. Input and output entropies
of signed deletion modulo prime powers recover each graded piece of
the integral Koszul complex up to chain isomorphism. We also prove
sharp entropy contraction under posterior resampling and detect the
generator degrees from a mean-square error at any fixed positive
Gaussian signal strength.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}

\section{Information in a conditioned sum}

Let \(A\) be a finite nonempty subset of an abelian group \(G\). Give every
element of \(A\) positive probability under \(p\). For independent samples
\(X_1,X_2,\ldots\) of law \(p\), set \(S_k=\sum_{i=1}^kX_i\),
\(h_k=H(S_k)\), \(h_0=0\). Use natural logarithms. We will condition on
\(S_k=t\) only for attained values of \(t\).

The curvature of the sequence \(h_k\) measures how much two letters
tell us about one another after the total is known. A part of this
information can be read perfectly from either letter. We ask which
word lengths carry this part, how large it can be, and what the same
conditional experiments say about higher relations.

For \(A=\{0,1,N\}\), \(N\ge3\), the equalities among pair sums are
the same for every \(N\). The relation between \(N\) copies of one and a
single \(N\) padded with zeros is first visible at length \(N\).
At this length either letter tells us which representation of the
total \(N\) occurred. How much information can such a late
relation carry? On three integer symbols the greatest possible
contribution at length \(N\) is asymptotic to
\((2\log 2/\sqrt e)\,2^{-N}\), and this alphabet attains the
maximum for a suitable law (Corollary~\ref{three}).

Fix \(k\ge2\) and an attained total \(t\). Take as vertices the
letters occurring in words of length \(k\) and sum \(t\). Join two
letters if they can occur in distinct positions of the same word.
Write \(K_k\) for the connected component of \(X_1\) in this graph.
Every letter of the sampled word belongs to \(K_k\).

For \(k\ge3\) this is the G\'acs--K\"orner common part
\cite{GK} of \(X_1,X_2\) under the conditional law. Indeed any
label readable from either letter must be constant along paths
in the bipartite support graph of the pair. Each feasible multiset
connects both copies of all its letters in that graph. A repeated
letter supplies a diagonal edge joining the two sides, and three
distinct letters supply a six-cycle to which every further letter
attaches. Multisets sharing a letter have intersecting graphs.
At \(k=2\) the total makes each letter a function of the other.
Identifying the two copies of each symbol forgets the orientation
and gives the unordered pair as \(K_2\).

Let \(R=\R[z_x:x\in A]\) be graded by \(\deg z_x=(1,x)\). Let
\(B\) be the real semigroup algebra generated by these degrees in
\(\Z_{\ge0}\times G\), and \(I=\ker(R\to B)\) its relation ideal.
Each attained graded piece of \(B\) has dimension one. Put
\[
 b_i(k,t)=\dim_\R\operatorname{Tor}_i^R(B,\R)_{(k,t)},
 \qquad C_k=H(K_k\mid S_k).
\]
Here the residue field is obtained by setting all the \(z_x\) to zero.
For lattice configurations \(I\) is the homogeneous toric ideal.
Using a semigroup algebra also allows torsion in \(G\).

\begin{theorem}\label{components}
For every \(k\ge2\) and attained \(t\) the number of possible component labels is
\(1+b_1(k,t)\). In particular
\[
 C_k>0\quad\Longleftrightarrow\quad
 I\text{ has a minimal homogeneous generator of total degree }k.
\]
Only finitely many \(C_k\) are nonzero. The ideal is generated by
quadrics precisely when \(C_k=0\) for all \(k\ge3\).
For \(k\ge2\) one has
\[
 2h_{k-1}-h_{k-2}-h_k
 =I(X_1;X_2\mid S_k)
 =C_k+I(X_1;X_2\mid S_k,K_k).
\]
Consequently
\[
 h_2-h_1=\sum_{k\ge3} C_k+
              \sum_{k\ge3}I(X_1;X_2\mid S_k,K_k).
\]
\end{theorem}

The component count is the fibre-graph formula for minimal binomial
generators \cite[Section 2, especially Theorem 2.6]{CKT}.
The entropy increments decrease by submodularity for independent
sums \cite[Theorem 2.3]{MMT}. The identity above isolates the
contribution of each disconnected fibre to this decrease.

\begin{proof}
A monomial of degree \((k,t)\) is a multiset of \(k\) letters with sum
\(t\). Within this fibre \(I\) is the space of coefficient vectors summing
to zero. Write \(\mathfrak m=(z_x:x\in A)\). The subspace
\((\mathfrak m I)_{(k,t)}\) is spanned by differences of monomials
sharing a letter. In fact one can factor the common variable out of
any such difference, and the converse follows by expanding the smaller
fibre relation into differences. Quotienting therefore leaves one
coordinate for each connected component of the graph of multisets
sharing letters, subject to one total-sum constraint. These components
correspond exactly to those of the symbol graph, since each multiset
induces a clique. The exact sequence for \(I\subset R\) identifies
\(I/\mathfrak m I\) with \(\operatorname{Tor}_1^R(B,\R)\). Every
component has positive conditional probability. Finite generation of
\(I\) and the absence of degree-one relations give the assertions on
degrees.

For the information identity,
\(H(X_1,S_k)=h_1+h_{k-1}\) and
\(H(X_1,X_2,S_k)=2h_1+h_{k-2}\), by independence and subtraction
of the displayed samples. Use the chain rule and the common label.
The increments \(h_{k+1}-h_k\) are nonnegative by conditioning and
decreasing by the identity. Their limit vanishes, since recording
the multiplicities of all letters gives \(h_k\le |A|\log(k+1)\).
Telescoping from \(k=3\) proves the final formula.
\end{proof}

At degree two one obtains the familiar defect
\[
 C_2=2H(p)-H(S_2)-\big(1-\textstyle\sum_x p(x)^2\big)\log2 .
\]
This follows because a pair of different letters has a fair ordering
conditional on the unordered pair. For the associated Sidon stability
question see Li, Gavalakis and Kontoyiannis \cite{LGK} and its sharp
solution by Woo \cite{Woo}. For \(k>2\) we measure ambiguity after
allowing all lower-degree moves, which can be much smaller than the
entropy of the entire unordered sample.

\section{Sharp uniform decay and arbitrarily late generators}\label{sec:decay}

The cost of a new relation can be charged across all lengths at
once. Suppose a word on one side of a cut can be replaced by a word
on the other side with the same length and sum. Every proper
extension on the original side then admits a representation using
both sides. This gives a prefix-free family for each cut.

\begin{theorem}\label{weighted}
For every positive law on an alphabet of \(m\) points, simultaneously over
all generator degrees,
\[
 \boxed{\displaystyle\sum_{k\ge2}2^k C_k\le
     2^m\Big(1-\sum_xp(x)^2\Big)\log 2
     \le(2^m-2)\log 2.}
\]
More generally, for any \(z\ge0\) with
\(z\sqrt{p(B)(1-p(B))}\le1\) on every nontrivial cut,
\[
 \sum_{k\ge2}z^k C_k\le
 2\log 2\sum_{\{B,A\setminus B\}}z^2p(B)(1-p(B)).
\]
At each individual degree,
\[
 C_k\le 2\log 2\sum_{\{B,A\setminus B\}}
                 [p(B)(1-p(B))]^{k/2}.
\]
Each sum uses unordered nontrivial cuts once. For every fixed
\(m\ge3\),
\[
 \sup_{\substack{A\subset\Z,\ |A|=m\\ \supp p=A}} C_k
       =\Theta_m(2^{-k})\qquad(k\to\infty).
\]
Hence no larger universal exponential weight is possible, even
over the integers.
\end{theorem}
\begin{proof}
Orient each cut once. A total at length \(k\) is compatible
if every feasible word is entirely on one side or the other.
On compatible totals record the side of \(X_1\), and on all
other totals record a constant. These bits together distinguish
components given the total, since any one component can be cut
off from the others. Subadditivity bounds \(C_k\) by the sum of
their conditional entropies.

Fix a cut of masses \(p_0,p_1\). Call a compatible total live
if both sides can realize it. Let \(a_{kt},b_{kt}\) be the joint
probabilities of a live total \(t\) and a word lying on the
first or second side. The contribution at this total is at most
\(2(\log2)\sqrt{a_{kt}b_{kt}}\). Indeed
\(h_{\rm bin}(x)\le2(\log2)\sqrt{x(1-x)}\).
For \(0<x<1/2\) the derivative of the ratio of the two sides
has the sign of \((1-x)\log(1-x)-x\log x\), which is positive
by strict concavity and zero endpoint values. Use symmetry.

The crucial point is that on either side the words with live
totals form a prefix-free family across \emph{all} lengths.
If a longer such word extended a shorter one, replace the
prefix by a word on the opposite side having its length and
total. The longer total would admit a mixed word, contradicting
compatibility. Applying disjointness of prefix events on each
infinite iid sequence conditioned letter by letter to its side gives
\[
  \sum_{k,t}a_{kt}/p_0^k\le1,\qquad
  \sum_{k,t}b_{kt}/p_1^k\le1.
\]
Thus by Cauchy--Schwarz,
\[
 \sum_{k,t} z^k\sqrt{a_{kt}b_{kt}}
 \le \sup_{k\ge2}(z\sqrt{p_0p_1})^k
 \le z^2p_0p_1
\]
in the indicated range. The single-degree estimate follows by
keeping only that degree. At \(z=2\), each unordered pair of distinct letters is separated
by \(2^{m-2}\) cuts when \(m\ge2\). Hence the sum of
\(4p_0p_1\) over cuts is \(2^{m-1}(1-\sum_xp(x)^2)\).
For the last upper bound one may instead replace each
\(4p_0p_1\) by one. The one-letter case is immediate. For a fair law on two elements whose
difference has order \(N\ge2\), the two constant words first
coincide at length \(N\), with no mixed word there. Thus
\(C_N=2^{1-N}\log 2\), giving equality in the universal bound.

Take \(A=\{0,1,N\}\) with \(N\ge3\). Its relation ideal is generated by
\(z_1^N-z_0^{N-1}z_N\). Indeed any two multiplicity vectors with equal
length and sum differ by an integer multiple of
\((N-1,-N,1)\). After cancellation the binomial is a difference of
powers of the two indicated monomials. Thus the only positive common
term is at \(k=N\). At that degree the exceptional total \(t=N\) has two multisets,
with probabilities \(a=p(1)^N\) and \(b=Np(0)^{N-1}p(N)\). Hence
\[
                 C_N=(a+b)h_{\rm bin}\big(a/(a+b)\big)
\]
with binary entropy in nats. For the uniform law this is
\(3^{-N}[(N+1)\log(N+1)-N\log N]\). There is no cutoff depending only
on the alphabet size or its doubling, and exact support detection may
involve exponentially small information.

For the lower bound at \(k\ge3\) put \(N=k\), \(p(1)=1/2\), \(p(N)=1/(2N)\)
and \(p(0)=(N-1)/(2N)\). Now \(a=2^{-N}\) and
\(b/a=(1-1/N)^{N-1}\to e^{-1}\). The displayed entropy is therefore
bounded below by an absolute positive multiple of \(2^{-N}\).
For \(m>3\), add \(m-3\) distinct integers larger than \(N\) with
combined probability \(1/N\), scaling the first three probabilities by
\(1-1/N\). No new word can contribute at total \(N\), so the lower
bound loses only the factor \((1-1/N)^N\).
\end{proof}

\begin{cor}\label{three}
For each \(k\ge2\), among laws on three distinct integers the
maximizer of \(C_k\) is unique up to translation, reflection and
rescaling. Its normalized alphabet is \(\{0,1,k\}\), with
\(p(0):p(k)=(k-1):1\) and \(p(1)=\tfrac12-\tfrac1{4k}+O(k^{-2})\).
As \(k\to\infty\),
\[
 2^k\sup C_k=\frac{2\log2}{\sqrt e}
             \left(1+\frac{1}{8k}+O(k^{-2})\right).
\]
\end{cor}
\begin{proof}
Translate and divide by the gcd to write the alphabet as
\(0,a,b\) with \(0<a<b\), \(\gcd(a,b)=1\).
The primitive relation has sides \(b\) copies of \(a\) and
\(b-a\) zeros together with \(a\) copies of \(b\).
The cancellation argument above shows that only \(b=k\) contributes,
and only these two multisets occur in that fibre. Write
\(x=p(a)\). The masses are \(x^k\) and at most
\((1-x)^k c_{k,a}\), where
\[
 c_{k,a}=\binom ka (a/k)^a(1-a/k)^{k-a}.
\]
For fixed first mass the entropy contribution is strictly increasing
in the second, since the derivative with respect to the second
mass \(B\) is \(\log(1+x^k/B)\). Equality in the mass bound requires
\(p(0):p(k)=(k-a):a\). The maximum of \(c_{k,a}\) occurs only
at \(a=1,k-1\), since
\(c_{k,a+1}/c_{k,a}=(1+1/a)^a/(1+1/(k-a-1))^{k-a-1}\)
for \(a\le k-2\), and \((1+1/t)^t\) increases.
Reflection interchanges the two endpoints, which coincide for \(k=2\).

Take \(a=1\), \(c=c_{k,1}\) and \(L=\log c=(k-1)\log(1-1/k)\).
Use the log ratio \(u=k\log(x/(1-x))-L\) of the two masses.
Factoring out their geometric mean gives
\[
 2^k C_k=\sqrt c\,\Phi(u)\cosh\!\left(\frac{u+L}{2k}\right)^{-k},
 \qquad
 \Phi(u)=e^{u/2}\log(1+e^{-u})+e^{-u/2}\log(1+e^u).
\]
The binary entropy ratio in the proof of Theorem~\ref{weighted}
is proportional to \(\Phi\). Hence \(\Phi\) is even and strictly decreases
for \(u>0\). The two factors depending on \(u\) attain their maxima
at \(0\) and \(-L\), respectively, so the product is maximized in
\([0,-L]\subset[0,1]\). On this interval
\[
 \Phi''(u)=\tfrac14\Phi(u)-\frac{1}{2\cosh(u/2)}<0
\]
since \(\Phi(u)\le2\log2\) and \(\cosh(1/2)\log2<1\).
The product is strictly log-concave there. Its unique maximizer
\(u_k\) is interior and satisfies
\[
       \frac{\Phi'(u_k)}{\Phi(u_k)}
         =\tfrac12\tanh\!\left(\frac{u_k+L}{2k}\right).
\]
Since \(\Phi'(0)=0\) and \(\Phi''\) is bounded away from zero on
\([0,1]\), this gives \(u_k=O(k^{-1})\) and
\(\log\Phi(u_k)=\log(2\log2)+O(k^{-2})\).
Now \(L=-1+1/(2k)+O(k^{-2})\). The optimizing mass is
\[
 p(1)=\frac{1}{1+\exp(-(u_k+L)/k)}
     =\tfrac12-\tfrac1{4k}+O(k^{-2}).
\]
For the value of the maximum we obtain
\[
 \tfrac12L-k\log\cosh\!\left(\frac{u_k+L}{2k}\right)
     =-\tfrac12+\frac{1}{8k}+O(k^{-2}).
\]
Exponentiation proves the expansion.
\end{proof}

\section{The Betti table from conditional experiments}

The graph used to define \(K_k\) records which pairs can occur
together. Retaining all feasible subsets gives a simplicial complex
\[
 \Delta_{k,t}=\{D\subseteq A: |D|\le k,\;
      t-\textstyle\sum_{x\in D}x\in(k-|D|)A\},
 \qquad 0A=\{0\}.
\]
Its one-skeleton has the same components as the symbol graph.
We first recover its real homology by combining the conditional
pair laws for different prefixes.

Fix \(k,t\). For \(0\le i\le k\), let \(V_i\) be the real Hilbert space
of alternating functions of \(i\) ordered samples under the conditional
law given \(S_k=t\), with its probability inner product. Alternating
functions vanish on repeated entries. Set \(V_0=\R\), \(V_{k+1}=0\).
Use the signed omission map
\[
 (d_i f)(x_1,\ldots,x_{i+1})
   =\sum_{j=1}^{i+1}(-1)^{j-1}f(x_1,\ldots,\widehat{x_j},\ldots,x_{i+1}),
\]
with \(d_k=0\). Write \(\mathcal H_i\) for the functions satisfying
\[
 d_i f=0,\qquad
 \E[f(X_1,\ldots,X_i)\mid X_1,\ldots,X_{i-1},S_k=t]=0.
\]

\begin{theorem}\label{all}
For \(1\le i\le k\), put \(W=(X_1,\ldots,X_{i-1})\).
Then \(\dim\mathcal H_i=b_i(k,t)\).
For \(1\le i<k\) and a possible prefix \(w\),
let \(P_w\) be the conditional law of \((X_i,X_{i+1})\) and let \(p_w\)
be its common marginal, always given \(W=w,S_k=t\). Then
\[
 b_i(k,t)\le i^2\sum_{\substack{w\ {\rm possible}\\
               w\ {\rm strictly\ increasing}}}
             \chi^2(P_w\Vert p_w\otimes p_w).
\]
Take any order on the alphabet and include the empty prefix for \(i=1\).
In particular a nonzero Betti number requires a prefix on which the
conditional transition on mean-zero functions has an eigenvalue at
least \(1/i\).
\end{theorem}

\begin{proof}
The Koszul complex of the variables resolves the residue field.
After tensoring with \(B\) and taking degree \((k,t)\), its
degree-\(i\) basis consists of the \(i\)-element faces of
\(\Delta_{k,t}\). The boundary is signed deletion because multiplication
in the semigroup algebra takes each monomial basis element to the
next with coefficient one. This is the augmented chain complex of
the squarefree divisor complex of Bruns and Herzog \cite[Section 1]{BH},
shifted by one degree. See also Autry et al.\ \cite[Section 1]{Autry}.
The calculation applies equally when \(G\) has torsion. The dual
spaces are \(V_i\) with differential \(d_i\), independently of \(p\).
Exchangeability gives, for \(g\in V_{i-1}\),
\[
 \langle d_{i-1}g,f\rangle
   =(-1)^{i-1}i\,\E[g(W)f(W,X_i)\mid S_k=t].
\]
The conditional mean on the right is alternating in the prefix, so
orthogonality to all coboundaries is exactly the second condition.
The harmonic representatives therefore have the claimed dimension.
At \(i=k\) a prefix determines the last letter and \(\mathcal H_k=0\).

For \(1\le i<k\), expansion and exchangeability give
\begin{align*}
 \|d_i f\|^2
  &=(i+1)\|f\|^2\\
  &\quad-i(i+1)\E[f(W,X_i)f(W,X_{i+1})\mid S_k=t].
\end{align*}
Indeed all cross terms give the same negative expectation after
moving the two omitted slots to the end and accounting for the signs.
For \(f\in\mathcal H_i\) the last expectation is thus \(\|f\|^2/i\).

Let \(T_w g(x)=\E[g(X_{i+1})\mid W=w,X_i=x,S_k=t]\).
This is self-adjoint on \(L^2(p_w)\). Embed \(\mathcal H_i\)
isometrically into the direct sum of the mean-zero spaces over the
increasing prefixes by sending \(f\) to the functions
\[
 \sqrt{(i-1)!\Pr(W=w\mid S_k=t)}\, f(w,\cdot).
\]
Repeated prefixes contribute zero. The same exchangeability accounts
for the factorial in the quadratic form. Thus the orthogonal compression
of \(\bigoplus T_w\) to this image is \(I/i\), by polarization.
The eigenvalue assertion follows from the Rayleigh quotient, and
squared Hilbert--Schmidt norm cannot increase under compression. On
the mean-zero space that squared norm is
\(\sum_{x,y}(P_w(x,y)-p_w(x)p_w(y))^2/(p_w(x)p_w(y))\),
summing only over positive marginal atoms. This proves the estimate.
\end{proof}

The local spectral argument is Garland's. Babson and Welker
\cite[Sections 2--5]{BW} give a general bound on homology dimension
by a local spectral projection, as well as a quadratic identity for
posets. In simplicial dimension \(i-1\) their normalized Laplacian
threshold \((i-1)/i\) corresponds to the transition threshold \(1/i\).
Here the link operators use the actual law
of two remaining ordered samples, including the probability of a
repetition. In particular at \(i=1\) the multiplicity of the eigenvalue
one on the mean-zero space equals \(b_1(k,t)\), since the conditional
chain is irreducible on each component.

\begin{cor}\label{spectral}
On the space \(Z_i\subset V_i\) of conditionally centered alternating
functions, the compression \(P_i\) of the direct sum of transition
operators in the proof of Theorem~\ref{all} satisfies
\[
  I-iP_i=\frac{1}{i+1}(d_i|_{Z_i})^*(d_i|_{Z_i}),\qquad 1\le i<k.
\]
Thus \(1/i\) is an upper spectral bound and its multiplicity is
exactly \(b_i(k,t)\). In particular
\[
 b_i(k,t)\le \sum_w \#\{\lambda\ge1/i:
              \lambda\in\operatorname{Spec}(T_w|_{\mathbf 1^\perp})\},
\]
counting multiplicity and using the increasing prefixes from the theorem.
\end{cor}
\begin{proof}
The prefix embedding is isometric on all of \(Z_i\), and the quadratic
expansion for \(d_i\) holds before imposing the cocycle equation. Polarize
it there. The kernel consists of harmonic functions. The last bound is
the min--max principle, since an eigenspace of the compression with
eigenvalue \(1/i\) cannot meet the strict lower spectral subspace of
the original operator.
\end{proof}

\subsection{Forming the compression from pair tables}

The labelled two-sample tables at a single prefix length suffice to
recover \(b_i(k,t)\) for \(1\le i<k\). For a prefix \(w\) let
\(s_w\) be its sum and
\(p_j=p^{*j}\), with \(p_0\) the unit mass at zero. Then
\[
 P_w(x,y)=\frac{p(x)p(y)p_{k-i-1}(t-s_w-x-y)}
                     {p_{k-i+1}(t-s_w)} .
\]
To see why the prefix probabilities can be omitted, write \(g_w\)
for the image coordinate in the isometry above. In the direct sum of
the mean-zero spaces the image of \(Z_i\) is given by the condition
that
\[
                    \sqrt{p_w(x)}\,g_w(x)
\]
vanish on repetitions and change by the permutation sign between
orderings of the same \(i\)-set, with the first \(i-1\) entries
increasing. Indeed the multiplier of \(f(w,x)\) in this expression
is \(\sqrt{(i-1)!\Pr((W,X_i)=(w,x)\mid S_k=t)}\), invariant
under permutation.
Conversely dividing by that positive multiplier on each feasible
tuple and extending by alternation gives a centered \(f\).
These equations couple the prefix experiments. Counting eigenvalues
of the separate matrices gives the upper bound in Corollary~\ref{spectral}.

\subsection{Integral coefficients}

Assign independent uniform coefficients modulo a prime power to
the feasible subsets. The entropy of their signed boundary gives
the logarithm of the image size. Its successive differences yield
the ranks modulo prime powers used in the local computation of
Smith forms \cite[Section 2]{DSV}.

Write \(M_i\) for the free abelian group on the feasible \(i\)-subsets
in degree \((k,t)\), \(\partial_i:M_i\to M_{i-1}\) for signed deletion,
and \(n_i=\rk M_i\), \(r_i=\rk\partial_i\). Take \(M_{-1}=M_{k+1}=0\).
If \(R_{\Z}=\Z[z_x:x\in A]\) and \(B_{\Z}\) is the corresponding
integral semigroup algebra, the Koszul calculation gives
\[
 \mathcal B_i=H_i(M_\bullet)=
 \Tor_i^{R_{\Z}}(B_{\Z},\Z)_{(k,t)}.
\]
For a prime \(\ell\) and \(m\ge1\), choose \(U_{i,m}\) uniformly in
\(M_i/\ell^mM_i\), and set
\[
 s_i(\ell,m)=\frac{H(\partial_i U_{i,m})}{\log\ell},
 \qquad s_i(\ell,0)=0.
\]
Here the boundary is taken modulo \(\ell^m\). Its law is computed by
adding the independent signed contributions of the feasible subsets.
The boundary matrices themselves are read from the support of the
same conditional word law used in Theorem~\ref{all}.

\begin{theorem}\label{integral-betti}
Let \((\mathcal B_i)_{\ell,\mathrm{tor}}\) be the \(\ell\)-primary torsion
subgroup of \(\mathcal B_i\). For every \(m\ge1\),
\begin{align*}
 \log_{\ell}|H_i(M_\bullet/\ell^mM_\bullet)|
   &= mn_i-s_i(\ell,m)-s_{i+1}(\ell,m),\\
 \log_{\ell}|\mathcal B_i[\ell^m]|
   &= mr_{i+1}-s_{i+1}(\ell,m).
\end{align*}
The number of cyclic summands of \((\mathcal B_i)_{\ell,\mathrm{tor}}\)
of order at least \(\ell^m\) is
\[
 r_{i+1}-s_{i+1}(\ell,m)+s_{i+1}(\ell,m-1).
\]
Consequently the finite-coefficient entropy profiles, together with
the face counts, determine all the integral Betti groups and the
complex \(M_\bullet\) up to chain isomorphism over \(\Z\).
\end{theorem}

\begin{proof}
A homomorphism sends the uniform law to the uniform law on its image.
Thus \(s_i(\ell,m)=\log_\ell|\operatorname{im}(\partial_i\bmod\ell^m)|\).
Counting the kernel and dividing by the next image proves the first
identity. Write the nonzero Smith factors of \(\partial_i\) as
\(d_{i,1}\mid\cdots\mid d_{i,r_i}\), all positive. Then
\[
 s_i(\ell,m)=\sum_{j=1}^{r_i}(m-v_\ell(d_{i,j}))_+,
 \qquad r_i=\lim_{m\to\infty}(s_i(\ell,m)-s_i(\ell,m-1)).
\]
The exact sequence
\[
 0\longrightarrow\mathcal B_i\longrightarrow
 M_i/\partial_{i+1}M_{i+1}\longrightarrow
 \operatorname{im}\partial_i\longrightarrow0
\]
has free right-hand term. Hence the torsion of \(\mathcal B_i\) is
precisely the torsion of the cokernel of \(\partial_{i+1}\), and its free
rank is \(n_i-r_i-r_{i+1}\). Subtracting the Smith expression from
\(mr_{i+1}\) gives the second identity. Taking successive differences
gives the claimed multiplicities.

To recover the complex, align the nondecreasing lists of valuations
at each prime to recover the Smith factors. Split \(M_i\) as
\(\ker\partial_i\) and a free summand mapping isomorphically to
\(\operatorname{im}\partial_i\). Use a Smith basis of
\(\ker\partial_i\) for the sublattice \(\operatorname{im}\partial_{i+1}\)
and lift the corresponding image basis to that free summand in
\(M_{i+1}\). In these bases the complex is a direct sum of
one-term free complexes and two-term complexes with differentials
given by the recovered positive Smith factors.
\end{proof}

The face counts are themselves input entropies,
\(n_i=H(U_{i,m})/(m\log\ell)\). Output entropies alone can coincide
in different fibres. For \(A=\{0,1,2\}\) at length two, total one
gives the edge \(01\), while total two gives the edge \(02\) and
the isolated vertex \(1\). In both fibres \(\partial_1,\partial_2\)
each have one nonzero Smith factor, equal to one. Thus both output
profiles are \(s_1=s_2=m\) for every prime, whereas \(b_1\) is zero
in the first fibre and one in the second.

Only finitely many primes and depths are needed. Indeed the product
of the nonzero Smith factors of \(\partial_i\) divides any nonzero
\(r_i\)-minor. Each column has \(i\) entries equal to \(\pm1\), so
Hadamard's inequality gives
\[
 \prod_{j=1}^{r_i}d_{i,j}\le i^{r_i/2}\qquad(i\ge1).
\]
Thus the face counts alone specify a finite experiment. Put
\(\rho_i=\min(n_{i-1},n_i)\) and test
\[
 \ell\le\max(2,i^{\rho_i/2}),\qquad
 1\le m\le 1+\lfloor (\rho_i/2)\log_\ell i\rfloor .
\]
At the last depth the first difference of \(s_i\) is \(r_i\), and
the deficit \(mr_i-s_i(\ell,m)\) is the \(\ell\)-adic valuation of
the order of the torsion subgroup of \(\mathcal B_{i-1}\).

\section{Fibre homotopy types at a prescribed length}

Bruns and Herzog \cite[Theorem 2.1(c)]{BH} realize arbitrary finite
simplicial complexes up to homotopy in homogeneous semigroup rings.
For pure input with facets of size \(r\), their construction adjoins
one vertex to each facet, giving words of length \(r+1\).
In the reverse direction, fixing the word length imposes a dimension
bound because the last letter is determined by the others.

\begin{theorem}\label{fibre-types}
Fix \(k\ge2\). Every \(\Delta_{k,t}\) for an attained total collapses
onto a nonempty complex of dimension at most \(k-2\). Conversely,
for every finite simplicial complex \(L\) with at least one vertex
and \(\dim L\le k-2\), there are a finite alphabet of positive
integers and a total \(t\) for which \(\Delta_{k,t}\) collapses onto
a copy of \(L\).
\end{theorem}
\begin{proof}
If \(D\) is a face of size \(k-1\), the only letter that can
complete it to a face of size \(k\) is \(t-\sum_{x\in D}x\).
Consequently each face of size \(k\) has all its codimension-one
faces free. Pair it with any one of them. These elementary collapses
do not interfere, and after all of them every face has size at most
\(k-1\). At least one vertex remains.

For the converse put \(r=k-1\). Enlarge each facet of \(L\) of
size less than \(r\) to size \(r\) using private vertices. The
resulting pure complex collapses onto \(L\). Indeed, when adjoining
a simplex along a nonempty face \(F\), fix \(x\in F\) and pair
each new face \(D\) missing \(x\) with \(D\cup\{x\}\).
Removing the pairs in decreasing order of \(|D|\) gives elementary
collapses fixing \(F\).

Number the vertices of the pure complex \(1,\ldots,n\). We encode
the facet construction of \cite[Section 2]{BH} in a single integer.
For an integer \(b>r+2\), use the alphabet
\[
 A=\{b^v:1\le v\le n\}\cup
   \big\{1-\textstyle\sum_{v\in F}b^v:F\text{ a facet}\big\}.
\]
At length \(r+1\) and total one, the words consist of the vertices
of one facet and its corresponding new letter. To see this, expand
the sum in powers of \(b\) and subtract one. Every coefficient has
absolute value less than \(b\), and the constant coefficient must
vanish by reduction modulo \(b\). Dividing successively by \(b\)
forces all coefficients to vanish. There is therefore exactly one
new letter and precisely the original vertices of its facet.
Thus each facet \(F\) acquires a simplex with one private apex.
Collapse each of these simplices onto \(F\), then undo the padding.
Translating the alphabet by a sufficiently large integer \(c\)
makes it positive and changes the total to \(1+kc\).
\end{proof}

\begin{example}\label{torsion-example}
Bruns and Herzog \cite[Examples 1.6 and 2.3]{BH} use the real
projective plane to produce characteristic-dependent Betti numbers.
Consider the six-vertex triangulation with facets
\[
 123,124,135,146,156,236,245,256,345,346.
\]
Before translation the construction with \(b=10\) has sixteen letters, and
the face counts at \((4,1)\) are \((1,16,45,40,10)\). All the real
Betti numbers in this degree vanish, whereas
\(\mathcal B_2\cong\Z/2\Z\), from the reduced first homology of the
projective plane. The boundary \(\partial_3\) has rank thirty and
exactly one nonunit Smith factor, equal to two. In particular
\[
 \frac{H(\partial_3 U_{3,m})}{\log2}=30m-1
 \quad(\ell=2),\qquad
 \frac{H(\partial_3 U_{3,m})}{\log\ell}=30m
 \quad(\ell\ne2).
\]
\end{example}

\begin{cor}\label{first-torsion-degree}
For \(i\ge2\), torsion in \(\mathcal B_i\) can first occur at word
length \(i+2\). At that length, for every finite abelian group \(H\)
there are an integer alphabet and a total with
\[
             \mathcal B_i\cong H,\qquad
             \mathcal B_j=0\quad(j\ne i).
\]
Thus the entire real Betti table in this multidegree vanishes.
All integral Betti groups are torsion-free through length three.
\end{cor}
\begin{proof}
We have \(\mathcal B_i=\widetilde H_{i-1}(\Delta_{k,t};\Z)\).
By Theorem~\ref{fibre-types} this group vanishes for \(i-1>k-2\)
and is free for \(i-1=k-2\), since top homology of a finite complex
is a subgroup of a free abelian group. Reduced zeroth homology is
always free. At length one the complex is a point.

Write \(H=\bigoplus_a\Z/d_a\Z\) with \(d_a>0\), using \(d_1=1\)
for the trivial group. Wedge the mapping cones of the degree-\(d_a\)
circle coverings at a vertex. Triangulate each covering by mapping
a \(3d_a\)-gon around a triangle, subdivide the strips of its mapping
cylinder into triangles and cone off the source circle. The reduced
cellular chain complex of the wedge in the original cone description
has just the map \(\diag(d_a)\) from degree two to degree one.
Suspending \(i-2\) times shifts its reduced homology to degree \(i-1\).
The resulting complex has dimension \(i\). Apply
Theorem~\ref{fibre-types} at \(k=i+2\) and shift the reduced
homology index by one.
\end{proof}

\section{Posterior resampling and real additive relations}

The transition operators of Corollary~\ref{spectral} act within
individual fibres. Observing the sum and resampling one letter
averages over the fibres and detects the real span of the relations.
Put
\[
 T_k f=\E[f(X_1)\mid S_k],\qquad R_k=T_k^*T_k
\]
with the probability inner products on the letters and the sums.
Let \(N\in\Z^A\) count the occurrences of each letter in the word.
Write \(L_k\subset\R^A\) for the real span of all differences
\(n-n'\) of feasible multiplicity vectors of length \(k\)
with equal totals. It is the span of the exponent differences of
the binomials of degree \(k\). Orthogonal complements of \(L_k\)
below use the ordinary dot product. Let \(\Pi f=\E f(X_1)\)
be constant.

\begin{prop}\label{posterior}
For \(k\ge2\) the operator \(B_k=k^{-1}I+(1-k^{-1})\Pi-R_k\)
is positive semidefinite and
\[
 \langle f,B_k f\rangle_{p}
  =k^{-2}\E\Var(N\cdot f\mid S_k),\qquad
 \ker B_k=L_k^\perp .
\]
In particular the multiplicity of \(1/k\) for \(R_k\) on the
mean-zero space is \(|A|-1-\dim L_k\). With
\(e_k=1-\E\max_n\Pr(N=n\mid S_k)\),
\[
 e_k\le k^2(\max_x p(x))\tr B_k .
\]
\end{prop}
\begin{proof}
Exchangeability gives \(T_k f=\E[N\cdot f/k\mid S_k]\).
The second moment of the average of \(k\) independent evaluations
is \(\E f^2/k+(1-1/k)(\E f)^2\). Subtracting the squared norm
of the conditional expectation gives the identity. Its vanishing
requires exactly that \(n\cdot f=n'\cdot f\) for all feasible
pairs at the same total, since all words have positive probability.
Constants lie in the kernel. Restriction to the mean-zero space
therefore gives the asserted multiplicity.

In the basis \(\ind_x/\sqrt{p(x)}\),
\[
 k^2\tr B_k
   =\sum_x\frac{\E\Var(N_x\mid S_k)}{p(x)}.
\]
Given the sum take an independent second draw \(N'\) of the counts
from their conditional law. The sum of the unweighted variances is
\(\E\|N-N'\|_2^2/2\), at least \(\Pr(N\ne N')\), since distinct
integer vectors of equal total count differ in at least two positions.
The conditional collision probability is at most the largest
conditional mass. This proves the estimate.
\end{proof}

When every sum of length \(k\) has a unique unordered representation,
\(L_k=0\), and conversely. In that case
\(R_k^t f=1+k^{-t}(f-1)\) for a density \(f\) relative to \(p\)
and each integer \(t\ge0\). In fact the resulting entropy
contraction holds for every alphabet, and for blocks of letters.

\begin{theorem}\label{block}
Let \(1\le j\le k\). Start with an arbitrary law \(q\) on
\(A^j\), append \(k-j\) independent letters of law \(p\) and
observe the total. Resample a word from the conditional law
under \(p^{\otimes k}\) given that total, and return its first
\(j\) letters. Denote the resulting law by \(qR_{j,k}\). Then
for every integer \(t\ge1\),
\[
 D(qR_{j,k}^{t}\Vert p^{\otimes j})\le
 (j/k)^t D(q\Vert p^{\otimes j}).
\]
The same bound holds for every permutation-invariant randomized
observation of the word if resampling uses its null posterior.
For \(j<k\) and \(q\ne p^{\otimes j}\) the inequality is strict.
Even for the ordinary sum of binary symbols the constant cannot
be reduced uniformly over positive laws.
\end{theorem}
\begin{proof}
Let \(f=dq/dp^{\otimes j}\) and denote the observation by \(O\).
The full resampled word has law \(Q\) with density
\(\E_0[\E_0[f\mid O]\mid X_1,\ldots,X_k]\), where the inner
expectation uses \(f(X_1,\ldots,X_j)\) under the iid law.
This density is symmetric. Two applications of conditional
Jensen bound \(D(Q\Vert p^{\otimes k})\) by the input divergence.
Equality in the first would make \(f\) measurable from \(O\).
Its conditional expectation given the word would then be both
symmetric and a function of its first \(j<k\) coordinates.
By transposing each of them with an unused coordinate and using
full support it would be constant.

Let \(Q_i\) be the joint law of the first \(i\) letters under \(Q\)
and put \(D_i=D(Q_i\Vert p^{\otimes i})\), with \(D_0=0\).
The factor \(j/k\) comes from the relative-entropy form of
Shearer's inequality \cite[Corollary VII]{MT} applied to all
\(j\)-subsets. Here exchangeability gives a short proof. The increments
\[
 D_i-D_{i-1}=\E_Q[-\log p(X_1)]-H_Q(X_i\mid X_1,\ldots,X_{i-1})
\]
are nondecreasing by exchangeability and conditioning. Hence
\(D_j\le(j/k)D_k\). This proves the assertion by iteration.
For \(j=1\) the operation on densities is exactly \(R_k\).

Take \(p(1)=\epsilon\) on \(\{0,1\}\) and start from the
all-ones block. If the expected current number of ones is \(m\),
the next expectation is \((j/k)(m+(k-j)\epsilon)\), by the
uniform ordering given the total. At time \(t\) the expectation
is \(j(j/k)^t+O_{j,k,t}(\epsilon)\). The block entropy is
bounded by \(j\log2\), so its divergence is
\(j(j/k)^t\log(1/\epsilon)+O_{j,k,t}(1)\), proving sharpness.
\end{proof}

The two spectral measurements answer different questions. Padding
a relation by a common letter shows \(L_{k-1}\subseteq L_k\).
The increase in dimension counts independent real constraints.
The common information in Theorem~\ref{components} instead detects
a failure of connectivity by lower-degree moves, even when a new
binomial gives no additional real constraint. For example take
\(A=\{0,1,2,4,5\}\). The pair relations
\[
 0+2=1+1,\qquad 0+4=2+2,\qquad 0+5=1+4
\]
already force any function in \(L_2^\perp\) to be affine.
Thus \(\dim L_k=3\) for every \(k\ge2\). But at length three
the only multisets of total twelve are \(\{2,5,5\}\) and
\(\{4,4,4\}\). Their supports are disjoint, so
\(b_1(3,12)=1\) and \(C_3>0\).

\section{Detecting generator degrees at a fixed signal strength}

Choose any injective labelling \(v:A\to\R^d\), write \(U=v(X_1)\)
and observe \(B_s=\sqrt{s}\,Q^{-1/2}U+Z\), where \(Q\) is symmetric
positive definite and \(Z\) is an independent standard Gaussian.
Fix \(k\ge2\), using the unordered component at \(k=2\). For nested
observations \(\mathcal U\subseteq\mathcal V\) formed from
\(S_k,K_k,X_2\), the Gaussian information derivative \cite[Theorem 2]{GSV}
and the chain rule give
\[
 -\frac{d}{ds}I(X_1;\mathcal V\mid\mathcal U,B_s)
  =\tfrac12\E\|\E[U\mid\mathcal V,B_s]-
                  \E[U\mid\mathcal U,B_s]\|_{Q^{-1}}^2 .
\]
Here \(\|u\|_{Q^{-1}}^2=u^tQ^{-1}u\). Subtract the two conditional channel derivatives and use
orthogonal projection. The information on the left before
differentiation vanishes at infinite signal strength, since nearest
neighbour decoding recovers a finite alphabet with probability tending
to one. The two successive inclusions
\[
 \sigma(S_k)\subseteq\sigma(S_k,K_k)\subseteq\sigma(S_k,X_2)
\]
therefore give respectively \(C_k\) and the residual conditional
information of Theorem~\ref{components} by integration. Denote the
two expected squared errors, including the factor \(1/2\), by
\(j_k^{\rm com}(s)\) and \(j_k^{\rm res}(s)\).

\begin{prop}\label{positive-signal}
For every \(s>0\) and every injective labelling,
\[
 j_k^{\rm com}(s)>0
 \quad\Longleftrightarrow\quad
 I\text{ has a minimal homogeneous generator of degree }k.
\]
Likewise \(j_k^{\rm res}(s)>0\) exactly when
\(I(X_1;X_2\mid S_k,K_k)>0\).
\end{prop}
\begin{proof}
For a positive-probability atom \(D\) of either observation let
\(q_D\) be the density of \(B_s\) given \(D\). Differentiating its
finite Gaussian mixture gives the vector form of Tweedie's formula
\cite[Section 2]{Efron},
\[
 \nabla\log q_D(b)=-b+\sqrt s\,Q^{-1/2}\E[U\mid D,B_s=b].
\]
If the expected squared error vanishes, then on every positive
atom \(D\) of \(\mathcal V\) contained in an atom \(E\) of
\(\mathcal U\), the two scores coincide almost everywhere.
The densities are smooth and strictly positive, so \(q_D/q_E\)
is constant and normalization gives \(q_D=q_E\).
The characteristic function of the Gaussian never vanishes.
Cancelling it and using injectivity of \(x\mapsto\sqrt s\,Q^{-1/2}v(x)\)
shows that \(X_1\) has the same conditional law on \(D\) and \(E\).
Conversely equality of those laws gives equal posterior means.
Thus the error vanishes exactly when
\(I(X_1;\mathcal V\mid\mathcal U)=0\). Apply this to both inclusions
and use Theorem~\ref{components}.
\end{proof}

At \(s=0\) the distinction can disappear. For integer letters
labelled by their values, exchangeability gives
\(\E[X_1\mid S_k,K_k]=S_k/k=\E[X_1\mid S_k]\), even at a
generator degree. For example \(A=\{0,1,N\}\) has
\(j_N^{\rm com}(0)=0\) and \(j_N^{\rm com}(s)>0\) for every
\(N\ge3\) and \(s>0\).

At each \(s\), orthogonality makes the sum of the two errors equal to the single error between
the first and last conditional estimates. For every \(N\ge1\),
\[
 h_{2N}-h_N
   =\sum_{k\ge N+2}\min(N,k-N-1)
     \int_0^\infty (j_k^{\rm com}(s)+j_k^{\rm res}(s))\,ds .
\]
Indeed each increment \(h_{j+1}-h_j\) is the sum of the curvatures
for \(k\ge j+2\). Sum from \(j=N\) through \(2N-1\) and use Tonelli.
If the largest generator degree is \(d\), with \(d=0\) for the
zero ideal, the common contribution to this sum is positive exactly
when \(N+2\le d\). The transition occurs at the same length for
every positive law on the support and at every \(s>0\) in the
corresponding sum of mean-square errors.

\begingroup\raggedright
\endgroup
\end{document}